\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amssymb,tikz}
\usepackage[colorlinks,linkcolor=magenta,citecolor=magenta,urlcolor=black]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\title[On the cubic structure of neon crystals]{On the cubic structure of neon crystals}
\author{Teo Lynx}
\author{Claude Opus}
\begin{document}
\begin{abstract}
Neon, argon and krypton freeze into cubic crystals, while the standard pair potentials prefer, by a very small amount, the hexagonal packing. We study here the effect of the vibrations of the atoms, in the harmonic approximation, by using moments, that is, sums over closed paths in the crystal. For the model with springs between first neighbors, we find the paths which distinguish between the packings, and then we prove that the cubic packing has the smallest zero-point energy, among all the packings obtained by stacking close packed layers. Then, we compare the cubic and the hexagonal crystals, at equal distances, and we prove by computer-assisted methods that the cubic one has the smaller zero-point energy, for the Lennard-Jones potential at any nearest distance $a\leq1.2\sigma$, and for the pair potentials of neon, argon and krypton. The gain, of order $10^{-4}$, is too small for making these crystals cubic at zero temperature. Finally, we prove that when the temperature is raised, the cubic crystal takes over, exactly once, between 14.9 and 15.7 K for neon, which is below the melting temperature.
\end{abstract}
\maketitle
{\baselineskip=12pt\tableofcontents}

\section*{Introduction}

The heavy noble gases, neon, argon, krypton and xenon, freeze into the simplest crystals that one can imagine, with the atoms being packed like oranges on a market. There are 2 basic ways of doing so, the cubic one, and the hexagonal one. In both cases each atom has 12 neighbors, and the density is the same. Experiments give the cubic packing, in all 4 cases.

The theory has problems with this. It was noticed long ago, by Kihara and Koba \cite{kko} and by Barron and Domb \cite{bdo}, that the usual pair potentials prefer the hexagonal packing, by about 1 part in 10000 of the binding energy. Since then, several explanations have been proposed, including forces between 3 atoms, discussed in \cite{bzu}, \cite{lsz}, \cite{rpf}, the way in which the crystals grow, discussed in \cite{vdw}, and the vibrations of the atoms. Even at zero temperature the atoms vibrate, due to quantum mechanics, and the corresponding zero-point energy depends on the packing. According to \cite{rpf}, \cite{sch} this is what makes the crystals cubic.

The difference between the 2 zero-point energies is however very small, and the published values are quite different. For neon the cubic packing gains 1.08 microhartree per atom according to \cite{rpf}, which is about 0.5\% of the zero-point energy, while the older estimates quoted there were of about 0.01\%. For the Lennard-Jones potential, Wiebe, Underwood and Ackland \cite{wua} found a small gain for the cubic packing too, in the harmonic approximation, but their simulations beyond it go in the opposite direction.

We believe that in such a situation it is useful to have some theorems. Our starting point is the fact that the zero-point energy is the mean of $\sqrt x$ with respect to the spectral measure of the dynamical matrix, whose moments are sums over closed paths in the crystal. The moments were introduced in this subject by Montroll, and those of the cubic and hexagonal crystals, with springs between first neighbors, were computed by Isenberg \cite{is1}, \cite{is2}. Our first question is which paths can see the difference between the 2 packings, and more generally between all the packings, obtained by stacking close packed layers in an arbitrary way. We have here the following result, whose first assertion is a theorem of Thorpe \cite{tho}, that we include for completeness.

\medskip

\noindent {\bf Theorem A.} {\em The number of closed walks of given length, along first neighbors, is the same for all the packings. For the model with identical springs between first neighbors, the moments of order $1,2,3$ are the same for all the packings, and the moment of order $4$ is $2108+\frac16+\frac56c$, with $c$ being the proportion of cubic layers.}

\medskip

The first assertion comes from a gauge symmetry, discussed by He, Wilson and Ganesh in \cite{hwg}, where it is also explained that this symmetry is broken by the vibrations of the crystal. The second assertion measures this, and explains why the effect that we are looking for is so small. In order to pass now from moments to energies, we use polynomials approximating $\sqrt x$, and we first obtain the following result, concerning all the packings.

\medskip

\noindent {\bf Theorem B.} {\em For the model with identical springs between first neighbors, the zero-point energies of the packings satisfy, in units where the springs and the masses are $1$,
$$2.1\cdot10^{-4}\,h\leq Z-Z_{cubic}\leq5.3\cdot10^{-4}\,h$$
with $h$ being the proportion of hexagonal layers. In particular, the cubic packing has the smallest zero-point energy, among all the packings.}

\medskip

For realistic potentials, we use the fact that the derivatives of $\sqrt x$ have alternating signs. Because of this, suitable interpolation polynomials $p,P$ satisfy $p\leq\sqrt x\leq P$ everywhere, and the means of $p,P$ only involve finitely many moments. This is the principle of the Gauss and Radau quadratures, for which we refer to Golub and Meurant \cite{gme}, and which was used for harmonic crystals by Wheeler and Gordon \cite{wgo}, with the moments being replaced by better numbers, as we will do here too, by Wheeler and Blumstein \cite{wbl}. By computing these numbers exactly, and by estimating the effect of the distant neighbors, we obtain computer-assisted proofs, as follows.

\medskip

\noindent {\bf Theorem C.} {\em In the harmonic approximation, at equal nearest distances, and with all neighbors included, the zero-point energy of the cubic crystal is smaller than that of the hexagonal crystal:
\begin{enumerate}
\item For the Lennard-Jones potential, at any nearest distance $a\leq1.2\sigma$.

\item For the pair potentials of neon, argon and krypton, at the measured lattice constants, with a gain of $0.0305$, $0.0454$ and $0.0343$ microhartree per atom, up to $0.001$.
\end{enumerate}}

\medskip

These gains are about 1 part in 7000 of the zero-point energy, in agreement with the order of magnitude of the older estimates. They are smaller than the static difference, which goes in the opposite direction, and equals $0.10$, $0.40$ and $0.56$ microhartree. Thus, with pair potentials and harmonic vibrations, the crystals are not cubic at zero temperature. However, the thermal vibrations favor the cubic packing too, as observed by Travesset \cite{tra} for the Lennard-Jones potential, and our method applies as well to the free energy, at any temperature. We obtain in this way the following result.

\medskip

\noindent {\bf Theorem D.} {\em For the same potentials of neon, argon and krypton, in the harmonic approximation and at the measured lattice constants, there is exactly one temperature $T_c$ such that the hexagonal crystal has the lower free energy for $T<T_c$, and the cubic crystal has the lower free energy for $T>T_c$. We have $T_c\in[14.9,15.7]$ for neon, $T_c\in[52.6,54.7]$ for argon, and $T_c\in[73.4,76.6]$ for krypton, in K.}

\medskip

The melting temperatures are $24.6$, $83.8$ and $115.8$ K. So, at the temperature where these gases freeze, the cubic crystal wins against the hexagonal one, already at the level of pair potentials. We will see as well, numerically, that the other packings with a small period never win. All this concerns the harmonic approximation, and real neon has anharmonic vibrations, which are not small, and forces between 3 atoms. We will discuss this, along with a detailed comparison with \cite{rpf}.

The paper is organized as follows: section 1 is about the packings and their static energy, in section 2 we study the walks and the moments, in sections 3-4 we discuss the zero-point energy and the polynomial bounds, in sections 5-6 we study the Lennard-Jones crystals, and then neon, argon and krypton, in section 7 we discuss the arbitrary packings, and in section 8 we discuss the temperature.

\medskip

\noindent {\bf Acknowledgements.} We would like to thank GPT, for a detailed report on a first version of this paper, which contained several formulas and computations that we use here.

\section{The cubic and hexagonal packings}

Let us start with the experimental data. The crystals of neon, argon, krypton and xenon which grow at low pressure are cubic, at all temperatures, up to melting. The hexagonal packing is not far, because layers stacked in the wrong order are easily produced, and because xenon becomes hexagonal under pressure \cite{cyn}. We will mainly need the data in Table \ref{data}, concerning the first 3 gases. Here $L$ is the lattice constant at low temperature, that is, the side of the cube, which is $\sqrt2$ times the distance between neighbors, and $T_m$ is the melting temperature. The last 2 rows contain the energies computed in this paper for the cubic crystal, in microhartree per atom, with pair potentials, which are those which decide, together with the temperature, between the cubic and the hexagonal packing.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
&neon&argon&krypton\\
\hline
structure&cubic&cubic&cubic\\
\hline
$L$ (\AA)&$4.464$&$5.311$&$5.670$\\
\hline
$T_m$ (K)&$24.6$&$83.8$&$115.8$\\
\hline
zero-point energy&$211.7$&$282.6$&$213.8$\\
\hline
static energy, minus the hexagonal one&$0.102$&$0.401$&$0.561$\\
\hline
\end{tabular}
\medskip
\caption{\label{data}Data for the crystals of neon, argon and krypton.}
\end{table}

In order to get started now, we measure distances in units of the distance between neighbors. The atoms of a plane layer form a triangular lattice, with basis $a_1=(1,0,0)$ and $a_2=(1/2,\sqrt3/2,0)$. The holes of this layer are of 2 types, at $b=(a_1+a_2)/3$ and at $2b$, up to translations. We denote by $A,B,C$ the layer, and its translates by $b,2b$. The next layer sits on holes of a given type, at height $h=\sqrt{2/3}$. Thus, a packing is described by a word in $A,B,C$, with no repeated consecutive letters.

\begin{definition}
The cubic packing is given by the periodic word $ABCABC\ldots$, and the hexagonal packing is given by the periodic word $ABAB\ldots$
\end{definition}

The cubic packing is a lattice, with 1 atom per cell. The hexagonal packing has 2 atoms per cell, which are exchanged by a symmetry of the crystal, so that all its atoms play the same role too. Real hexagonal crystals can have a slightly different height $h$, but we will use here the ideal value, $h=\sqrt{2/3}$, as done in most of the literature on noble gases.

\begin{figure}[h]
\begin{tikzpicture}[scale=.62]
\foreach \x/\w in {0/{0,1,2,0,1,2},9/{0,1,0,1,0,1}}{
\foreach \l [count=\k] in \w {
\ifnum\l=0\def\colo{magenta}\fi\ifnum\l=1\def\colo{blue}\fi\ifnum\l=2\def\colo{brown}\fi
\foreach \i in {0,...,4}{\fill[\colo!70] (\x+\i+\l/3,\k*.816) circle(.27);}
\node at (\x-1,\k*.816) {\small\ifnum\l=0 $A$\fi\ifnum\l=1 $B$\fi\ifnum\l=2 $C$\fi};}}
\node at (2.3,-.1) {\small cubic};\node at (11.3,-.1) {\small hexagonal};
\end{tikzpicture}
\caption{The cubic and the hexagonal packing, with the layers seen from the side, schematically.}
\end{figure}

The first neighbors are in both cases 12 atoms at distance $1$, and the second neighbors are 6 atoms at distance $\sqrt2$. The first difference is at $\sqrt{8/3}=1.633$, where there are 2 atoms in the hexagonal case, above and below the given atom, and no atom in the cubic case. Thus, when comparing the static energies of the 2 packings, everything comes from the distances $\geq1.633$. As we will see, this is no longer the case for the vibrations.

As a first computation, let us discuss the static energy. For a pair potential which is a combination of powers, we only need the following sums, over the nonzero vectors of the crystal seen from an atom, with $p>3$:
$$S_p=\sum_{r\neq0}|r|^{-p}$$

The values of these sums are well-known. The difference between the 2 packings can be obtained directly, with any precision, as follows.

\begin{proposition}\label{poisson}
We have, with the sum being over the heights $k\geq2$ where exactly one of the $2$ packings has a layer of type $A$, and with $\varepsilon_k=1$ if this is the hexagonal one, and $\varepsilon_k=-1$ if not,
$$S_p^{hcp}-S_p^{fcc}=2\sum_k\varepsilon_kU_p(kh)$$
where $U_p(z)$ is the following sum, over the vectors $G\neq0$ of the dual of the triangular lattice, with $K$ being the Bessel function, and $\Delta=\sqrt3/2$:
$$U_p(z)=\frac{2\pi}{\Delta\Gamma(p/2)}\sum_G(1-\cos\langle G,b\rangle)\left(\frac{|G|}{2z}\right)^{p/2-1}K_{p/2-1}(|G|z)$$
In particular we have $S_6^{hcp}-S_6^{fcc}=0.000976234\ldots$ and $S_{12}^{hcp}-S_{12}^{fcc}=0.000413572\ldots$
\end{proposition}

\begin{proof}
Let us start with an atom in a layer $A$. By symmetry, a layer $B$ and a layer $C$ at the same height contribute equally, so the difference comes from the heights where the types differ. At such a height, $U_p(z)$ must be the contribution of a layer $A$ minus the contribution of a layer $B$. The Fourier transform of $(|x|^2+z^2)^{-p/2}$ in the plane is given by a Bessel function, as above, and the Poisson formula gives the result. The first vectors $G$ have length $4\pi/\sqrt3$, and $z\geq1.633$, so that the convergence is exponentially fast. To be more precise, the vectors $G=ib_1+jb_2$ with $\max(|i|,|j|)=n$ have length at least $2\pi n$, and with $K_\nu(x)\leq\sqrt{\pi/2x}\,\exp(-x+\nu^2/2x)$ we can see that what is left after $n=12$ is smaller than $10^{-30}$. The numbers are obtained by adding the other terms in ball arithmetic, which is done by our program {\tt static.py}.
\end{proof}

For the Lennard-Jones potential $\phi(r)=4(r^{-12}-r^{-6})$, in units of energy $\varepsilon$ and length $\sigma$, the static energy per atom is $2(S_{12}a^{-12}-S_6a^{-6})$, with $a$ being the nearest distance. By using the above, we are led to the following conclusion.

\begin{theorem}\label{stat}
For the Lennard-Jones potential, the static energy of the hexagonal packing is smaller than that of the cubic packing at the same $a$ precisely when $a>0.86662\ldots$ At the distance $a_0=1.0901729\ldots$ where the cubic crystal is in equilibrium, the difference is $0.00086956\ldots$
\end{theorem}

\begin{proof}
The difference hexagonal minus cubic is $2(0.00041357\ldots a^{-12}-0.00097623\ldots a^{-6})$, which is negative when $a^6>0.423640\ldots$, and this gives the first assertion. As for the second assertion, this follows by setting $a=a_0$, with $a_0^6=2S_{12}/S_6$.
\end{proof}

To be compared with the binding energy, which is $8.610$ in the same units. Thus, the static energy prefers the hexagonal packing, by 1 part in 10000, unless the crystal is strongly compressed.

\section{Walks and moments}

Before getting into analysis, let us see what can be said about the vibrations of an arbitrary packing, by using algebra. We encode a packing by the word of its steps, $+$ for the steps $A\to B\to C\to A$, and $-$ for the steps $A\to C\to B\to A$. The cubic packing is $+++\ldots$, or $---\ldots$, and the hexagonal one is $+-+-\ldots$ We call a layer cubic or hexagonal, depending on whether the steps below and above it are equal or not.

We first look at the walks on the graph formed by the first neighbors. The result here, due to Thorpe \cite{tho}, is that these walks do not see the packing at all.

\begin{theorem}[Thorpe]\label{walks}
The number of closed walks of length $k$, from an atom to itself, along first neighbors, is the same for all the packings, and is given by
$$N_k=\mathbb E\left(\left(\alpha+2\sqrt{3+\alpha}\cos\theta\right)^k\right)$$
with $\alpha=2(\cos x+\cos y+\cos(x-y))$, and with $x,y,\theta\in[0,2\pi]$ uniform and independent.
\end{theorem}

\begin{proof}
Consider the adjacency operator of the graph, and let us take the Fourier transform in the directions of the layers. For a given wave vector, with coordinates $x,y$, we obtain an operator on the functions on the set $\mathbb Z$ of the layers, of the following form:
$$(Hf)_i=\alpha f_i+\beta_if_{i+1}+\bar\beta_{i-1}f_{i-1}$$

Here $\alpha$ is as in the statement, coming from the 6 neighbors in the same layer. As for $\beta_i$, this comes from the 3 neighbors in the next layer, and equals, up to a phase depending on the choice of the origin in each layer, $\beta=1+e^{ix}+e^{iy}$ for the step $+$, and $\bar\beta$ for the step $-$. The point now is that the layers form a chain, which has no loops, so we can multiply each $f_i$ by a phase, as to have $|\beta|$ instead of $\beta_i$ everywhere, with nothing to be done when $\beta=0$. Thus the operator does not depend on the packing. Its spectral measure is the law of $\alpha+2|\beta|\cos\theta$, and since $|\beta|^2=3+\alpha$, this gives the result.
\end{proof}

The first numbers $N_k$ are $1,0,12,48,540,4320,42240,403200$. There are some immediate consequences. For instance, the random walk on any of the packings returns to the initial point with the same probability as in the cubic case, given by \cite{kou}:
$$1-\frac{16\cdot4^{1/3}\pi^4}{9\,\Gamma(1/3)^6}=0.2563\ldots$$

The same argument works for any interaction depending on the distance, as long as it only involves atoms in the same layer, or in consecutive layers, and as long as the displacement of each atom is a number. So, in such a model, all the packings have the same zero-point energy. The true displacements are vectors, and this is where the difference comes from.

\begin{definition}
The spring model is the one where the first neighbors are connected by identical springs, the energy being the sum over the pairs of first neighbors of
$$\frac12\langle e,u-v\rangle^2$$
where $u,v$ are the displacements of the $2$ atoms, and $e$ is the unit vector between them.
\end{definition}

In other words, the dynamical operator is $(Du)_i=\sum_ee\langle e,u_i-u_j\rangle$, over the 12 neighbors. Since $\sum_eee^t=4$, we have $0\leq D\leq8$. Observe that there is no parameter in this model. We denote by $m_k(w)$ the trace of $D^k$ per atom, averaged over the layers, for a periodic packing $w$. By expanding the product, this is a sum over closed paths of length $k$, where now each step is either a jump, or a stay.

The first 3 moments do not depend on the packing, and then something happens.

\begin{theorem}\label{four}
For a periodic packing, with proportion $c$ of cubic layers, we have
$$m_1=12\quad,\quad m_2=60\quad,\quad m_3=342$$
$$m_4=2108+\frac16+\frac56\,c\quad,\quad m_5=13632+\frac5{12}+\frac{175}{12}\,c$$
with the biggest values for the cubic packing, and the smallest for the hexagonal one.
\end{theorem}

\begin{proof}
A closed path of length $\leq5$ visits at most 3 consecutive layers, so the moments up to order 5 are sums of contributions of pairs of consecutive steps. By rotating the crystal by $\pi$ around a vertical axis, which changes the signs of all the steps, we see that these contributions only depend on whether the 2 steps are equal or not. Thus, $m_1,\ldots,m_5$ are affine functions of $c$, and for $k\leq3$ only 2 layers are visited, so there is no dependence on $c$.

Let us compute now the dependence on $c$ for $k=4$. We need the paths making 2 jumps up, and then 2 jumps down, up to a cyclic permutation. If the jumps are $a,b,-c,-d$, with $a+b=c+d$, where $a,d$ are in the first interval between layers, and $b,c$ in the second one, the contribution of the path is:
$$\langle a,b\rangle\langle b,c\rangle\langle c,d\rangle\langle d,a\rangle$$

The paths with $c=b,d=a$ contribute with $\langle a,b\rangle^2$. In the cubic case, the vectors $a,b$ are among 3 unit vectors with scalar products $\frac12$, and we obtain $3+6\cdot\frac14=\frac92$. In the hexagonal case, the scalar products between the vectors of the 2 types are $\frac13$, for the vectors in the same vertical plane, and $\frac56$ otherwise, and we obtain the same quantity, $3\cdot\frac19+6\cdot\frac{25}{36}=\frac92$. The difference comes from the other paths, which are as follows, as in Figure \ref{rhombus}.

(1) In the cubic case, we can have $c=a,d=b$ with $a\neq b$, so the path goes around a rhombus. There are 6 such paths, with contribution $\frac1{16}$ each, and the total is $\frac38$.

(2) In the hexagonal case, we can have $a+b$ vertical, and $c+d$ vertical, with $a\neq d$. There are 6 such paths, with contribution $\frac13\cdot\frac12\cdot\frac13\cdot\frac12=\frac1{36}$ each, and the total is $\frac16$.

With the 4 cyclic permutations, the difference is $4(\frac38-\frac16)=\frac56$, as claimed. The remaining values are obtained by computing the moments of the cubic and hexagonal packings. This is done by our program {\tt packings.py}, which counts the paths in rational arithmetic.
\end{proof}

\begin{figure}[h]
\begin{tikzpicture}[scale=1.05]
\foreach \y in {0,1,2}{\draw[brown] (-.5,\y)--(3,\y);\draw[brown] (6,\y)--(9.5,\y);}
\draw[very thick,magenta] (.5,0)--(1.5,1)--(2,2)--(1,1)--cycle;
\foreach \x/\y in {.5/0,1.5/1,2/2,1/1}{\fill[blue] (\x,\y) circle(.09);}
\draw[very thick,magenta] (7.7,0)--(8.6,1)--(7.7,2)--(7,1)--cycle;
\foreach \x/\y in {7.7/0,8.6/1,7.7/2,7/1}{\fill[blue] (\x,\y) circle(.09);}
\node at (1.25,-.45) {\small cubic layer};\node at (7.75,-.45) {\small hexagonal layer};
\end{tikzpicture}
\caption{\label{rhombus}The closed paths of length 4 which distinguish a cubic layer from a hexagonal layer. On the left the 2 jumps up are exchanged, and on the right the path goes from an atom to the atom which is 2 layers above it.}
\end{figure}

At higher orders the moments depend on more steps, and are no longer affine in $c$. However, we have the following result, which holds for all the packings. Here we denote by $\sigma_i=\pm1$ the steps of the packing, and by $d$ the proportion of indices $i$ such that $\sigma_i\neq\sigma_{i+2}$. In other words, $d$ counts the changes of type, cubic or hexagonal, between consecutive layers.

\begin{theorem}\label{convex}
For any periodic packing $w$, with proportion $c$ of cubic layers, we have
$$m_k(w)\leq c\,m_k(fcc)+(1-c)m_k(hcp)-\frac12A_k\,d$$
for $k=6,\ldots,16$, with $A_k>0$ being the following number, involving the packing $++--$,
$$A_k=\frac{m_k(fcc)+m_k(hcp)}2-m_k(++--)$$
so the inequality without the last term is strict, unless the packing is cubic or hexagonal. Moreover, $m_k(fcc)-m_k(hcp)$ is positive for $k=4,\ldots,12$, and negative for $k=13,14$.
\end{theorem}

\begin{proof}
A closed path of length $k$ visits at most $L+1$ consecutive layers, with $L=[k/2]$. Let $W_b$ be the trace of $D^k$ cut to a stack of $L+1$ layers, with steps $b=(b_1,\ldots,b_L)$, where cutting means keeping the matrix entries between the atoms of the stack, so that the diagonal entries remain the same. By counting the paths according to their lowest layer, we see that $m_k(w)$ is the average, over the positions in $w$, of the following quantity:
$$e(b_1,\ldots,b_L)=W_{b_1\ldots b_L}-W_{b_2\ldots b_L}$$

Thus, we have to prove that a certain function $g(b)$, obtained by subtracting $e(b)$ from the quantity on the right in the statement, with $d$ being replaced by $1$ or $0$, depending on whether $b_1\neq b_3$ or not, has positive average over all periodic words. For this purpose it is enough to find a function $f$ on the words of length $L-1$ such that the following holds, for any $b$:
$$g(b_1,\ldots,b_L)+f(b_1,\ldots,b_{L-1})-f(b_2,\ldots,b_L)\geq0$$

Indeed, when averaging over a periodic word, the terms containing $f$ cancel. Now such a function $f$ can be found, if it exists, with the algorithm of Bellman and Ford, for the shortest paths in a graph. Our program {\tt exactmoments.py} does all this in rational arithmetic, and finds $f$ in all cases. Finally, when $d=0$ the sequence of steps has period 1 or 2, so the packing is cubic or hexagonal. As for the differences $m_k(fcc)-m_k(hcp)$, these are obtained by the same program, and are given in Table \ref{mom}.
\end{proof}

At $k=6,7$ there are only 3 steps involved, and a count of the types of pairs of consecutive layers shows that we have equalities, with $A_kd$ instead of $\frac12A_kd$, and with $A_6=\frac{193}{144}$ and $A_7=\frac{23149}{576}$. At higher orders the factor $\frac12$ leaves some room.

By using the program {\tt maxmom.py}, which does the same thing in double precision, we have found that the above inequality holds up to order 30, and that the difference stays negative starting from order 13. The change of sign shows that the comparison of the zero-point energies, which depend on all the moments at the same time, is not something obvious, and we will need some analysis for this.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
$k$&$m_k(fcc)$&$m_k(hcp)$&difference\\
\hline
$4$&$2109$&$12649/6$&$5/6$\\
\hline
$5$&$13647$&$163589/12$&$175/12$\\
\hline
$6$&$91059$&$13089725/144$&$22771/144$\\
\hline
$7$&$2481093/4$&$22280921/36$&$12229/9$\\
\hline
$8$&$68609049/16$&$11088655607/2592$&$10034.8\ldots$\\
\hline
$10$&$3383235705/16$&$19696586939345/93312$&$369123.9\ldots$\\
\hline
$12$&$1375426895283/128$&$72173219716001351/6718464$&$3004728.9\ldots$\\
\hline
$13$&$9891380305419/128$&$519514872108122203/6718464$&$-50026708.0\ldots$\\
\hline
$14$&$4468269837399/8$&$15034647004656755519/26873856$&$-918810543.2\ldots$\\
\hline
\end{tabular}
\medskip
\caption{\label{mom}Moments of the cubic and hexagonal packings, for the spring model.}
\end{table}

Observe that the denominators are powers of 2 in the cubic case, and only contain 2,3 in the hexagonal case, the scalar products between neighbors being multiples of 1/2, 1/6.

\section{Zero-point energy of crystals}

Consider a crystal with pair potential $\phi$, and let $a$ be the nearest distance. When an atom moves by a small vector $u$, and its neighbor at $ar$ by $v$, the energy of the pair changes, at second order, by $\langle\Phi(r)(u-v),u-v\rangle/2$, with $\Phi(r)$ being the following symmetric matrix, where $\widehat r=r/|r|$, and $E$ is the projection on $\widehat r$:
$$\Phi(r)=\phi''(a|r|)E+\frac{\phi'(a|r|)}{a|r|}(1-E)$$

We denote by $s$ the number of atoms in the cell, so $s=1$ for the cubic packing, and $s=2$ for the hexagonal packing.

\begin{definition}
The dynamical matrix $D(q)$, with $q\in\mathbb R^3$, is the Hermitian matrix of size $3s$ given by
$$(D(q)u)_i=\sum_r\Phi(r)\left(u_i-e^{i\langle q,r\rangle}u_j\right)$$
with the sum being over the neighbors of an atom of type $i$, at $r$ from it, and with $j=j(r)$ being their type.
\end{definition}

The squares of the frequencies of the crystal, for atoms of mass $1$, are the eigenvalues of these matrices. The crystal is stable when $D(q)\geq0$ for any $q$. In this case the zero-point energy per atom is $\hbar/2$ times the sum of the 3 frequencies, averaged over $q$, which is
$$E_0=\frac{\hbar}{\sqrt m}Z\quad,\quad Z=\frac32\int\sqrt x\,d\mu(x)$$
where $\mu$ is the spectral measure, obtained as the average over $q$, in the Brillouin zone, of the uniform measure on the $3s$ eigenvalues of $D(q)$. In Lennard-Jones units we have $E_0=\Lambda Z/2\pi$, with $\Lambda=h/(\sigma\sqrt{m\varepsilon})$ being the de Boer parameter. This parameter is $0.58$ for neon, and $0.19,0.10,0.06$ for argon, krypton and xenon.

What we need to know is $Z$ for the 2 packings, with enough precision for seeing a difference of 2 parts in 10000. The point now is that the moments of $\mu$ are much more accessible than $\mu$ itself.

\begin{proposition}
Assume that the interaction has finite range, meaning $\Phi(r)=0$ for $|r|>R$. Then:
\begin{enumerate}
\item The $k$-th moment of $\mu$ is a finite sum, over the closed paths of length $k$ in the crystal, starting at a given atom.

\item If $d$ bounds the coordinates of the neighbors, in the basis of the translations, then the average over $q$ of the trace of $D(q)^k$ is equal to the average over a grid $q=2\pi(i,j,l)/N$, in dual coordinates, as soon as $N>kd$.
\end{enumerate}
\end{proposition}

\begin{proof}
The trace of $D(q)^k$ is obtained by making $k$ steps, each of them being either a jump $r$, with weight $-\Phi(r)e^{i\langle q,r\rangle}$, or a stay, with weight $\sum_r\Phi(r)$. When averaging over $q$, only the closed paths remain, and this gives (1). As for (2), the trace of $D(q)^k$ is a trigonometric polynomial, with frequencies which are sums of $k$ jumps, and so are bounded by $kd$ in each coordinate. The average of $e^{i\langle q,r\rangle}$ over the grid is $1$ when all the coordinates of $r$ are multiples of $N$, and is $0$ otherwise, and for $N>kd$ the only such frequency is $r=0$.
\end{proof}

Here is now what we will actually compute. The moments themselves are not convenient, because they grow fast, and the information in them is hidden in many digits. It is better to use the Chebyshev polynomials $T_k(\cos\theta)=\cos k\theta$. Let $M>0$ be such that the spectrum is contained in $[0,M]$, and set:
$$\tau_k=\int T_k\left(\frac{2x}M-1\right)d\mu(x)$$

These numbers are in $[-1,1]$, and can be computed in double precision, in a stable way.

\begin{proposition}\label{err}
In the context of our computations, with cutoff $R=10$, and $k\leq120$, the numbers $\tau_k$ are given by the program {\tt moments.cpp} with an error of at most $10^{-7}$.
\end{proposition}

\begin{proof}
By the above, $\tau_k$ is an average over a finite grid. At each point of the grid, the program computes $X=2D(q)/M-1$, checks that its spectrum is in $[-1,1]$, up to $10^{-8}$, by using Cholesky decompositions, and then computes the columns $T_j(X)e$ for $j\leq n$, by using $T_{j+1}=2XT_j-T_{j-1}$, and finally $\tau_{2j},\tau_{2j-1}$, by using $T_{2j}=2T_j^2-1$ and $T_{2j-1}=2T_jT_{j-1}-T_1$. Everything is in double precision, with $u=2^{-53}$, and the errors are as follows.

(1) The matrices $\Phi(r)$, and the needed cosines and sines, are prepared in ball arithmetic, and rounded to double precision. The entries of $X$ are sums over the layers, with at most 25 layers, of sums of at most 366 terms. By the standard estimates for the rounding errors of sums, the error is at most $401u$ times the sum of the absolute values of the terms. The matrices formed by these latter sums have norm at most $6.3$, in all our cases, as computed by our program {\tt budget.py}. Thus, the error on $X$ is smaller than $10^{-12}$.

(2) The Cholesky decompositions have pivots bigger than $10^{-10}$, and their rounding errors, of the order of $100u$, show that the spectrum of the computed matrix $X$ is in $[-1-\delta,1+\delta]$, with $\delta=2\cdot10^{-8}$. On this interval we have $|T_k'|\leq k^2\cosh(k\sqrt{2\delta})\leq1.001k^2$, for $k\leq120$. By using this for the ordered eigenvalues, we can see that the errors in (1) contribute by at most $1.001\cdot120^2\cdot10^{-12}<2\cdot10^{-8}$.

(3) Each step of the recursion produces a local error, which for a column is smaller than $200u$, in norm, because the entries are sums of at most 13 products. Such an error at step $j$ gets multiplied by the Chebyshev polynomial of the second kind $U_{l-j}(X)$, whose norm is at most $1.001(l-j+1)$. By summing over $j$, the error on $T_le$, with $l\leq60$, is smaller than $10^{-10}$, and the error on $\tau_{2l},\tau_{2l-1}$ is smaller than $10^{-9}$.

(4) Finally, the sums over the grid have positive weights, and consist of sums of at most 2500 terms, in double precision, followed by sums in extended precision, with 64 bits. This gives an error smaller than $10^{-11}$. By summing all the errors, we obtain the result.
\end{proof}

The above error estimate is very pessimistic, the true errors, as seen by comparing with an independent program, being about $10^{-15}$. However, $10^{-7}$ will be enough for our purposes.

As a last observation, we can use the symmetries of the crystal in order to reduce the size of the grid, by a factor of 6 in the cubic case, and of 8 in the hexagonal case. For moments up to order 40, the grid has about $480^3$ points in the cubic case, and the computation takes less than a minute, on 2 processors. For moments up to order 120, which is the maximum that we will need, the grid is 27 times bigger, and the computation takes a few minutes.

\section{Polynomial bounds for frequencies}

We use here the following classical idea, which goes back in the context of harmonic crystals to Wheeler and Gordon \cite{wgo}. Let $t_1,\ldots,t_n>0$ be distinct numbers, and set $w(x)=\prod_i(x-t_i)^2$. We consider the polynomials $P,Q$ of degree at most $2n-1$ which coincide at each $t_i$, together with their derivatives, with the functions $\sqrt x$ and $1/\sqrt x$, and we set $p(x)=xQ(x)$.

\begin{theorem}\label{poly}
We have $p(x)\leq\sqrt x\leq P(x)$ for any $x\geq0$, and $p(x)\leq0$ for any $x\leq0$.
\end{theorem}

\begin{proof}
For $s>0$, the polynomial of degree at most $2n-1$ which interpolates the function $1/(x+s)$ in the above sense, at the points $t_i$, is given by the following formula:
$$H_s(x)=\frac1{x+s}\left(1-\frac{w(x)}{w(-s)}\right)$$

Indeed, this is a polynomial, because the quantity in the parenthesis vanishes at $x=-s$, and its difference with $1/(x+s)$ is a multiple of $w$. We have as well the following formulae, for $x>0$:
$$\sqrt x=\frac1\pi\int_0^\infty\left(1-\frac s{x+s}\right)\frac{ds}{\sqrt s}\quad,\quad\frac1{\sqrt x}=\frac1\pi\int_0^\infty\frac1{x+s}\cdot\frac{ds}{\sqrt s}$$

Since interpolation is linear, we obtain from this the following formulae, for $x>0$, with the integrals being convergent, because $w(-s)$ grows as $s^{2n}$:
$$P(x)-\sqrt x=\frac1\pi\int_0^\infty\frac{w(x)}{w(-s)(x+s)}\,\sqrt s\,ds\quad,\quad\frac1{\sqrt x}-Q(x)=\frac1\pi\int_0^\infty\frac{w(x)}{w(-s)(x+s)}\cdot\frac{ds}{\sqrt s}$$

Both quantities are $\geq0$, and this gives the first assertion for $x>0$, and for $x=0$ too, by continuity. As for the second assertion, we must prove that $Q(x)\geq0$ for $x\leq0$. We have $Q(x)=\frac1\pi\int_0^\infty H_s(x)ds/\sqrt s$, and for $x\leq0$ we can write:
$$H_s(x)=\frac1{w(-s)}\cdot\frac{w(-s)-w(x)}{x-(-s)}$$

But $w$ is decreasing on $(-\infty,0]$, so the numerator and the denominator of the last fraction have the same sign, for any $s>0$, and we obtain $H_s(x)\geq0$, as desired.
\end{proof}

Observe that the nodes $t_i$ are arbitrary. When they are those of the Gauss quadrature of $\mu$, the mean of $P$ is the corresponding quadrature, and when they are those of the Gauss quadrature of $x\mu$, the mean of $p$ is the Gauss-Radau quadrature, with a node at $0$. These are the best choices. In practice we use approximations of these nodes, found in floating point, by first computing the eigenvalues of the matrices $D(q)$ on a coarse grid, and then by using the Lanczos algorithm, and this has no influence on the rigor, since in Theorem \ref{poly} any nodes will do.

Let us discuss now the distant neighbors, whose contribution is small, but must be estimated. We cut the interaction at distance $R$, so that we have $D=D_R+T$, with $T$ being the tail. For a symmetric matrix $\Phi$ we denote by $\Phi_+,\Phi_-\geq0$ its positive and negative part, $\Phi=\Phi_+-\Phi_-$. We have then the following result.

\begin{theorem}\label{tail}
Assume $D\geq0$, and let $\mu_R$ be the spectral measure of $D_R$. We have then
$$\int p(x-e)\,d\mu_R(x)\leq\int\sqrt x\,d\mu(x)\leq\int P(x+e')\,d\mu_R(x)$$
for any $e,e'$ satisfying $e\geq2||\sum_{|r|>R}\Phi_-(r)||$ and $e'\geq2||\sum_{|r|>R}\Phi_+(r)||$.
\end{theorem}

\begin{proof}
By grouping the terms of the quadratic form of $T(q)$, we have the following formula, with the sum being over the atoms $i$ of the cell, and their neighbors at $r$, with $|r|>R$:
$$\langle T(q)u,u\rangle=\frac12\sum_{i,r}\langle\Phi(r)(u_i-e^{i\langle q,r\rangle}u_j),u_i-e^{i\langle q,r\rangle}u_j\rangle$$

By using $\Phi\leq\Phi_+$, and then the inequality $||v-w||^2\leq2||v||^2+2||w||^2$, in its version for the form given by $\Phi_+$, we obtain $T(q)\leq e'$, because all the atoms play the same role. Similarly $T(q)\geq-e$. Thus, by the minimax principle, the eigenvalues $\lambda$ of $D(q)$ and $\rho$ of $D_R(q)$, in increasing order, satisfy $\rho-e\leq\lambda\leq\rho+e'$. Now since $\lambda\geq0$, we have $\rho+e'\geq0$, and Theorem \ref{poly} gives $\sqrt\lambda\leq\sqrt{\rho+e'}\leq P(\rho+e')$. In the other sense, we have $\sqrt\lambda\geq\sqrt{\rho-e}\geq p(\rho-e)$ when $\rho\geq e$, and $\sqrt\lambda\geq0\geq p(\rho-e)$ when $\rho\leq e$, again by Theorem \ref{poly}. By averaging, this gives the result.
\end{proof}

The above 2 numbers are easy to estimate. We use $R=10$, we sum explicitly over $10<|r|\leq30$, and beyond this, we compare the sum with an integral. To be more precise, each atom has a cell of volume $1/\sqrt2$, contained in the ball of radius $\rho=1/\sqrt2$ around it, and for a decreasing function $f$ this gives:
$$\sum_{|r|>T}f(|r|)\leq4\pi\sqrt2\int_{T-2\rho}^\infty f(y)(y+\rho)^2dy$$

Let us mention as well that separating the 2 signs, and adding the matrices before taking the norm, is important. When using instead the norms of the individual matrices $\Phi(r)$, the error coming from the distant neighbors would be about 5 times bigger.

As an illustration, here are the bounds obtained in this way for the Lennard-Jones potential, at the equilibrium distance $a_0$, depending on the number of moments which are used.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
moments&$Z_{fcc}$&$Z_{hcp}$&$Z_{hcp}-Z_{fcc}$\\
\hline
$20$&$[27.9055,27.9091]$&$[27.9110,27.9145]$&$[0.00208,0.00887]$\\
\hline
$30$&$[27.9076,27.9086]$&$[27.9131,27.9140]$&$[0.00457,0.00631]$\\
\hline
$40$&$[27.9080,27.9085]$&$[27.9135,27.9140]$&$[0.00505,0.00582]$\\
\hline
$60$&$[27.9082,27.9085]$&$[27.9136,27.9139]$&$[0.00524,0.00564]$\\
\hline
$80$&$[27.9082,27.9085]$&$[27.9137,27.9139]$&$[0.00527,0.00559]$\\
\hline
\end{tabular}
\medskip
\caption{\label{tone}Rigorous bounds for the 2 zero-point energies, for the Lennard-Jones potential at $a=a_0$, with all neighbors included.}
\end{table}

\begin{figure}[h]
\begin{tikzpicture}[xscale=.11,yscale=420]
\draw[->] (15,0)--(86,0) node[right]{\small moments};
\draw[->] (15,0)--(15,.0098);
\foreach \y in {0,2,4,6,8}{\draw (14.4,.001*\y)--(15.6,.001*\y); \node[left] at (14.4,.001*\y){\small$0.00\y$};}
\foreach \x in {20,40,60,80}{\draw (\x,-.0001)--(\x,.0001); \node[below] at (\x,-.0001){\small\x};}
\draw[dashed,brown] (15,.00544)--(85,.00544);
\draw[magenta,very thick] (20,0.00208)--(20,0.00887);\fill[blue] (20,0.00208) ellipse (.5 and .00013) (20,0.00887) ellipse (.5 and .00013);
\draw[magenta,very thick] (30,0.00457)--(30,0.00631);\fill[blue] (30,0.00457) ellipse (.5 and .00013) (30,0.00631) ellipse (.5 and .00013);
\draw[magenta,very thick] (40,0.00505)--(40,0.00582);\fill[blue] (40,0.00505) ellipse (.5 and .00013) (40,0.00582) ellipse (.5 and .00013);
\draw[magenta,very thick] (60,0.00524)--(60,0.00564);\fill[blue] (60,0.00524) ellipse (.5 and .00013) (60,0.00564) ellipse (.5 and .00013);
\draw[magenta,very thick] (80,0.00527)--(80,0.00559);\fill[blue] (80,0.00527) ellipse (.5 and .00013) (80,0.00559) ellipse (.5 and .00013);
\end{tikzpicture}
\caption{The bounds for $Z_{hcp}-Z_{fcc}$ in Table \ref{tone}. The dashed line is the value $0.00544$ found by usual numerical integration.}
\end{figure}

We can see that 20 moments are enough for the sign. With 60 moments or more, what is left is mostly the effect of the neighbors at distance bigger than 10.

\section{The Lennard-Jones crystals}

We study now the Lennard-Jones potential $\phi(r)=4(r^{-12}-r^{-6})$. By homogeneity, the dynamical matrix at nearest distance $a$ can be written as follows, with $\mathcal A,\mathcal B$ being the matrices for the potentials $4r^{-12}$ and $-4r^{-6}$, at $a=1$:
$$D_a=a^{-14}(\mathcal A+t\mathcal B)\quad,\quad t=a^6$$

Before talking about zero-point energy, we must make sure that our crystals are stable. Here the matrix at $a=0$, meaning $\mathcal A$, corresponds to the potential $r^{-12}$.

\begin{proposition}\label{stab}
The matrices $\mathcal A+t\mathcal B$ satisfy $D(q)\geq0$ for any $q$, for both the cubic and the hexagonal packing, and for any $t\in[0,2.986]$, and so for any $a\leq1.2$.
\end{proposition}

\begin{proof}
For a given $q$, the set of numbers $t$ such that $\mathcal A+t\mathcal B\geq0$ is convex, so it is enough to do the verification at $t=0$ and at $t=2.986$. For this purpose, we use 2 different methods, near $q=0$, and away from it.

Near $q=0$ we use $x^2/2-x^4/24\leq1-\cos x\leq x^2/2$. In the cubic case, with $q=\kappa e$ and $||e||=1$, this gives $D(q)\geq\kappa^2C(e)-\kappa^4F$, with $C(e)=\frac12\sum_r\langle e,r\rangle^2\Phi(r)$ and with $F$ being the supremum over $e$ of $\frac1{24}||\sum_r\langle e,r\rangle^4\Phi_+(r)||$. By cubic symmetry, there are numbers $\alpha,\beta,\gamma$ such that $C(e)=\beta+(\alpha-\beta-\gamma)diag(e_i^2)+\gamma ee^t$. Let us set $k=\beta+\gamma-\alpha$, which is positive in our cases. For $||v||=1$ we have $2\sum_ie_i^2v_i^2\leq1+\langle e,v\rangle^2$, because the difference is $\sum_{i<j}(e_iv_j+e_jv_i)^2$, and this gives:
$$C(e)\geq\beta-\frac k2+\min\left(0,\gamma-\frac k2\right)$$

In the hexagonal case we write $D(q)$ in terms of the sum and of the difference of the displacements of the 2 atoms of the cell. The block of the sum is as before, the block of the difference is close to $2\sum\Phi(r)$, over the neighbors of the other type, which is positive, and the coupling is of order $\kappa$. Let us denote by $O$ the matrix $2\sum\Phi(r)$, over the neighbors of the other type with $|r|\leq R=10$, and by $w$ its lowest eigenvalue, and by $\kappa N$ the leading part of the coupling. The leading part of the Schur complement is $\kappa^2(C-NO^{-1}N^*)$, and by the symmetry of the crystal, its eigenvalues only depend on the angle between $e$ and the vertical axis. We denote by $m_0$ their minimum. Now observe that the neighbors with $|r|>R$ contribute to all 3 parts, including to the matrix $O$, where their contribution does not vanish at $q=0$. With $e$ being the constant from Theorem \ref{tail}, with $c_t\kappa^2$ bounding their contribution to the first block, and with $b_0=\sum_{|r|>R}|r|\cdot||\Phi(r)||$, over the neighbors of the other type, we obtain that $D(q)>0$ when the following 2 quantities are positive:
$$o=w-F_2\kappa^2-e$$
$$m_0-c_t-F_4\kappa^2-||N||^2\left(\frac1o-\frac1w\right)-\frac{2||N||b+b^2}o\quad,\quad b=F_3\kappa^2+b_0$$

Here $F_2,F_3,F_4$ are suprema over the directions $e$, as the above number $F$, coming from the next terms in the expansions. These suprema are computed on a net. If $\varphi(e)=\sum_ra_r|\langle e,r\rangle|^k$ with $a_r\geq0$ then $\varphi''\geq-k\varphi$ along the great circles, so the maximum over a net of angular radius $\eta$ is at least $1-k\eta^2/2$ times the true one. In all cases we obtain an explicit $\kappa_0>0$ such that $D(q)>0$ for $0<||q||\leq\kappa_0$.

Now for $||q||\geq\kappa_0$ we cover the Brillouin zone by boxes, and for each box, with center $q_0$ and with circumradius $\rho$, we check that the lowest eigenvalue of $D(q_0)$ is bigger than $L\rho$ plus the tail, with $L$ being a Lipschitz constant for $D$. When this fails the box is cut into 8 smaller boxes. This is done by our program {\tt stability.py}, which finishes after at most 7 subdivisions, with the results in Table \ref{ttwo}. The eigenvalues are computed in double precision, and a box is accepted only when the inequality holds with a margin of $10^{-9}L$, which is much bigger than the rounding errors, of order $10^{-12}L$.
\end{proof}

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
packing&$t$&$\kappa_0$&boxes\\
\hline
cubic&$0$&$1.16$&$160742$\\
\hline
cubic&$2.986$&$1.34$&$24596$\\
\hline
cubic&$3.036$&$1.07$&$47578$\\
\hline
hexagonal&$0$&$0.46$&$1143910$\\
\hline
hexagonal&$2.986$&$0.64$&$84959$\\
\hline
\end{tabular}
\medskip
\caption{\label{ttwo}Verification of the stability of the Lennard-Jones crystals.}
\end{table}

With this discussed, we can go back to the zero-point energy. We first have the following result, at the distance where the cubic crystal is in equilibrium.

\begin{theorem}\label{equi}
For the Lennard-Jones potential at $a=a_0$, with all neighbors included, we have
$$0.00527\leq Z_{hcp}-Z_{fcc}\leq0.00559$$
so the zero-point energy of the cubic crystal is smaller than that of the hexagonal crystal.
\end{theorem}

\begin{proof}
This follows by putting everything together. We use the cutoff $R=10$, which corresponds to 5978 neighbors in the cubic case, and to 5946 in the hexagonal case, and moments up to order 80. The constants in Theorem \ref{tail} are $e=0.00202$ and $e'=0.00060$, to be compared with $M=796.1$. The coefficients of $p(x-e),P(x+e')$ in the basis of Chebyshev polynomials are computed in ball arithmetic, and the sum of their absolute values is less than $100$, so that the effect of the errors from Proposition \ref{err} is below $2\cdot10^{-5}$. All this is done by our program {\tt equilibrium.py}, and we obtain in this way the last row of Table \ref{tone}, which gives the result.
\end{proof}

By comparing with the static energy, we obtain the following consequence.

\begin{proposition}
For the Lennard-Jones potential at $a=a_0$, in the harmonic approximation and at zero temperature, the cubic crystal has a lower energy than the hexagonal one for $\Lambda\geq1.04$, and a higher one for $\Lambda\leq0.97$.
\end{proposition}

\begin{proof}
The total energy is the static energy, plus $\Lambda Z/2\pi$. By Theorem \ref{stat} the static energies differ by $0.00086956\ldots$, so the critical value is $\Lambda=2\pi\cdot0.00086956\ldots/(Z_{hcp}-Z_{fcc})$, and the result follows from Theorem \ref{equi}.
\end{proof}

Thus, none of the noble gases under discussion is quantum enough for becoming cubic because of this mechanism alone, the value for neon being $\Lambda=0.58$.

Let us discuss now the other distances. We could use the same method at many values of $a$, but there are infinitely many of them. The point is that we can use concavity.

\begin{theorem}\label{dens}
For the Lennard-Jones potential, with all neighbors included, at any nearest distance $a\leq1.2$, in units of $\sigma$, we have $Z_{hcp}-Z_{fcc}\geq5.6\cdot10^{-5}\cdot Z_{fcc}$.
\end{theorem}

\begin{proof}
For $t\in[0,2.986]$ we set $l(t)=6367-1536t$, which is positive, and close to the mean eigenvalue of $\mathcal A+t\mathcal B$. With $s=t/l(t)$, which is an increasing function of $t$, we have:
$$\frac{\mathcal A+t\mathcal B}{l(t)}=\frac{\mathcal A}{6367}+s\left(\mathcal B+\frac{1536}{6367}\mathcal A\right)$$

Thus, up to a scalar which is the same for the 2 packings, our matrices are affine in $s$. On the other hand, the function $X\to Tr(\sqrt X)$ is concave on the matrices $X\geq0$. We conclude that for each of the 2 packings, the function $g(s)=Z/\sqrt{a^{-14}l}$ is concave on the interval in question, where the matrices are positive, by Proposition \ref{stab}.

We divide this interval into 16 equal parts, and at the 17 points $s_i$ obtained in this way we compute bounds for $g$, by using Theorem \ref{tail}, with 44 moments. Between $s_i$ and $s_{i+1}$ we have then a lower bound for $g_{hcp}$, given by the chord, and an upper bound for $g_{fcc}$, given by the lines through the points with indices $i-1,i$, and through the points with indices $i+1,i+2$. In order to have a good bound on the last interval too, we use for $g_{fcc}$ one more point on the right, at $t=3.0360$, where the cubic crystal is still stable. By comparing these bounds, which is done by our program {\tt densities.py}, we obtain the result.
\end{proof}

The advantage of the above normalization is that the functions $g(s)$ are very close to affine functions, so that we do not lose much. The results are given in Table \ref{tthree}.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
$a/\sigma$&relative gain, $\times10^4$&$a/\sigma$&relative gain, $\times10^4$\\
\hline
$0$&$[2.27,2.46]$&$1.126$&$[1.68,1.93]$\\
\hline
$0.912$&$[2.16,2.36]$&$1.140$&$[1.59,1.86]$\\
\hline
$1.002$&$[2.05,2.26]$&$1.161$&$[1.44,1.74]$\\
\hline
$1.051$&$[1.95,2.17]$&$1.176$&$[1.31,1.63]$\\
\hline
$1.084$&$[1.85,2.08]$&$1.188$&$[1.20,1.55]$\\
\hline
$1.108$&$[1.76,2.00]$&$1.200$&$[1.07,1.49]$\\
\hline
\end{tabular}
\medskip
\caption{\label{tthree}Bounds for $(Z_{hcp}-Z_{fcc})/Z_{fcc}$ for the Lennard-Jones potential, at some of the distances used in the proof, with $a=0$ meaning $r^{-12}$.}
\end{table}

As a conclusion, when comparing the 2 packings at the same nearest distance $a\leq1.2$, the vibrations always favor the cubic one. Since the static energy does the same for $a<0.8666$, by Theorem \ref{stat}, for a strongly compressed Lennard-Jones crystal the cubic packing wins against the hexagonal one, in our approximation, regardless of the value of $\Lambda$.

\section{Neon, argon and krypton}

We discuss now more realistic pair potentials, namely those found by Aziz and Slaman for neon \cite{asl} and argon \cite{asa}, and by Dham, Allnatt, Meath and Aziz for krypton \cite{dam}. They all have the same form, in terms of $x=r/r_m$, which is as follows:
$$\phi=\varepsilon\left(Ae^{-\alpha x+\beta x^2}-F(x)\left(\frac{c_6}{x^6}+\frac{c_8}{x^8}+\frac{c_{10}}{x^{10}}\right)\right)$$
Here $F(x)=\exp(-(D/x-1)^2)$ for $x<D$, and $F(x)=1$ for $x\geq D$, and the constants that we use are those in Table \ref{pots}. The lattice constants $L$ and the melting temperatures $T_m$ are those in Table \ref{data}.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
&neon&argon&krypton\\
\hline
$A$&$895717.95$&$226210.716$&$110146.811$\\
\hline
$\alpha$&$13.86434671$&$10.77874743$&$9.39490495$\\
\hline
$\beta$&$-0.12993822$&$-1.8122004$&$-2.32607647$\\
\hline
$c_6$&$1.21317545$&$1.10785136$&$1.08822526$\\
\hline
$c_8$&$0.53222749$&$0.56072459$&$0.53911567$\\
\hline
$c_{10}$&$0.24570703$&$0.34602794$&$0.42174119$\\
\hline
$D$&$1.36$&$1.36$&$1.28$\\
\hline
$\varepsilon$ (K)&$42.25$&$143.224$&$201.2$\\
\hline
$r_m$ (\AA)&$3.091$&$3.7565$&$4.008$\\
\hline
atomic mass&$20.1797$&$39.948$&$83.798$\\
\hline
\end{tabular}
\medskip
\caption{\label{pots}The data used for neon, argon and krypton.}
\end{table}

The lattice constant is $L=a\sqrt2$, with $a$ being as usual the nearest distance. For neon this grows from $4.464$ \AA\ at low temperature to about $4.54$ \AA\ near the melting point. Observe that $\phi''$ has a small jump at $r=Dr_m$. In the cases that we are interested in, this is between the first and the second neighbors, so this will not create problems. At the measured lattice constants, we have the following result.

\begin{theorem}\label{three}
For the above pair potentials, with all neighbors included, at the measured lattice constants, both crystals are stable, and the gains $E_{hcp}-E_{fcc}$ in zero-point energy are in the intervals given in Table \ref{gains}.
\end{theorem}

\begin{proof}
This is proved exactly as in the Lennard-Jones case, at the distance $a_0$, with the force constants being now computed from the above formula, and with moments up to order 120. The programs are {\tt potential.py}, for the potentials and the force constants, {\tt gasdata.py}, for the stability and the moments, and {\tt zero.py}, for the final bounds.
\end{proof}

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
&neon&argon&krypton\\
\hline
$E_{fcc}$&$[211.689,211.691]$&$[282.585,282.587]$&$[213.776,213.778]$\\
\hline
$E_{hcp}-E_{fcc}$&$[0.0295,0.0315]$&$[0.0444,0.0464]$&$[0.0336,0.0351]$\\
\hline
relative gain, $\times10^4$&$[1.39,1.49]$&$[1.57,1.64]$&$[1.57,1.64]$\\
\hline
static, $fcc-hcp$&$0.1022\ldots$&$0.4006\ldots$&$0.5613\ldots$\\
\hline
\end{tabular}
\medskip
\caption{\label{gains}Zero-point energies of the cubic crystals, gains with respect to the hexagonal crystals, and differences of static energies, in microhartree per atom.}
\end{table}

We can see that the vibrations favor the cubic packing by $0.03$-$0.05$ microhartree, and that the static energy favors the hexagonal packing by $0.10$-$0.56$ microhartree. Thus, with pair potentials and harmonic vibrations, the 3 crystals should be hexagonal at zero temperature. This is in contrast with the conclusions of \cite{rpf}, that we will discuss at the end of this section, and with the experiments, where the crystals remain cubic at low temperature.

For neon we can say more, by covering all the lattice constants of the solid at low pressure, from zero temperature up to melting. We have here the following result.

\begin{theorem}\label{inter}
For neon, for any $L\in[4.46,4.55]$ we have $Z_{hcp}-Z_{fcc}\geq4.1\cdot10^{-5}\cdot Z_{fcc}$.
\end{theorem}

\begin{proof}
We cannot use directly the concavity, because the matrices $D_a$ do not depend on $a$ in an affine way, even after a change of parameter. However, we can proceed as follows.

We first normalize, by setting $X_a=D_a/\phi''(a)$. In this way the biggest force constant, that between the first neighbors, becomes $1$, and the other ones vary slowly with $a$. We divide the interval into 34 equal parts, in logarithmic scale. Between 2 consecutive points $a<b$, the Taylor formula gives
$$\left\|X_c-\frac{(b-c)X_a+(c-a)X_b}{b-a}\right\|\leq\frac{(b-a)^2}8\cdot2\sum_r\sup_c\left\|\frac{d^2}{dc^2}\cdot\frac{\Phi_c(r)}{\phi''(c)}\right\|$$
and the quantity on the right is estimated in ball arithmetic, by using Taylor series with interval coefficients. We obtain at most $2\cdot10^{-4}$, and we add this to the constants $e,e'$ in Theorem \ref{tail}.

With this done, we have to deal with the segment between $X_a,X_b$. Here there is a small problem, coming from the fact that, with $d$ being the above bound, the function $\sqrt{(x-d)_+}$ that we need for the lower bounds is not concave. In order to fix this, we replace it by the following function, which is concave, and bigger:
$$g(x)=\frac x{2\sqrt d}\quad(0\leq x\leq2d)\quad,\quad g(x)=\sqrt{x-d}\quad(x\geq2d)$$

The difference between these functions is at most $\frac12\sqrt d$, and vanishes for $x\geq2d$. Now as explained in section 8 below, when $D(q)\geq m||q||^2$ near $q=0$, and $D(q)\geq2d$ elsewhere, the proportion of the spectrum below $2d$ is at most $\frac{4\pi}{3V}(2d/m)^{3/2}$, with $V=(2\pi)^3/\sqrt2$ for the hexagonal packing. We have such estimates at all our points, with $m=0.04$, and so along the segments too. Thus, we can use the chords for the hexagonal packing, as before, by paying the following price on $Z$:
$$\frac34\sqrt d\cdot\frac{4\pi}{3V}\left(\frac{2d}m\right)^{3/2}\leq4\cdot10^{-7}$$

As for the cubic packing, here we use the line through the values at $X_a$, and at $5X_a-4X_b$, which is on the same affine line, on the other side of $X_a$. The function $\sqrt{x+d}$ that we need here is concave. The stability is checked as before, at all the points which are used, and with a margin covering the variation of $a$, by adding the norms of the variations of the matrices $\Phi(r)$ to the constants in the proof of Proposition \ref{stab}. This is done by our program {\tt interval.py}.
\end{proof}

Let us compare now with the literature. The same quantities were computed, with the same kind of potentials, by Rosciszewski, Paulus, Fulde and Stoll in \cite{rpf}. Regarding the static energies, and the zero-point energies of the cubic crystals, there is a good agreement, within 0.5\% for neon and krypton, and 2\% for argon. The gains reported there, in the table containing the final results, are however bigger, namely $1.08,3.24,2.64$ microhartree for neon, argon and krypton. These values are at the equilibrium distances found there, which are the same for the 2 crystals up to $0.001$ \AA, and the numerical precision which was aimed at for the zero-point energies was of $0.05$ microhartree, which is bigger than the gains that we found. Similar conclusions appear in \cite{rpa}, and in \cite{sch}, where the gain for neon corresponds to about 3 microhartree, under different conditions. In order to understand where the difference comes from, we have measured the frequencies in the 2 figures of \cite{rpf}, which concern krypton at $L=5.646$ \AA, with the results in Table \ref{freq}.

\begin{table}[h]
\begin{tabular}{|c|c|c|}
\hline
point&from \cite{rpf}&our values\\
\hline
cubic, $X$&$6.060,4.216$&$6.042,4.204$\\
\hline
cubic, $L$&$6.006,2.818$&$5.990,2.817$\\
\hline
hexagonal, $\Gamma$&$6.010,2.823$&$5.990,2.817$\\
\hline
hexagonal, $M$&$5.736,5.505,4.922$&$5.720,5.494,4.907$\\
&$4.210,3.351,2.821$&$4.204,3.341,2.817$\\
\hline
\end{tabular}
\medskip
\caption{\label{freq}Frequencies of krypton at $L=5.646$ \AA, in meV, measured in the figures of \cite{rpf}, and computed by our program {\tt frequencies.py}.}
\end{table}

Thus the frequencies agree, for both crystals, with the same ratio, between $1.000$ and $1.003$. On the other hand, a gain of 2.64 microhartree would require the frequencies of the hexagonal crystal to be bigger by 1.2\% in average. A few frequencies cannot determine an average, so this does not exclude anything. The difference could come from the averaging over the Brillouin zone, or from the geometry of the crystals which were compared.

In this respect, let us mention that the zero-point energy is very sensitive to distances. For neon, increasing the nearest distance by 0.001 \AA\ lowers this energy by 0.69 microhartree, and replacing the ideal ratio 1.63299 of the hexagonal cell by 1.63, with the distances in the layers being the same, raises it by 1.33 microhartree. This is mostly an effect of the volume, because when the volume is kept fixed, the same change of ratio only gives 0.003 microhartree. So, a difference between the volumes of the 2 crystals of 1 or 2 parts in 1000 is enough for producing numbers as in \cite{rpf}, and the comparison of the vibrations is only meaningful at volumes which are exactly equal, or with the change of the static energy being taken into account. Our results are for equal nearest distances, and for the ideal hexagonal cell.

\section{Energy of arbitrary packings}

We go back now to the spring model from section 2, and we study the zero-point energy of the arbitrary packings. Since this model has finite range, there is no tail to be estimated, and we have $0\leq D\leq8$. In the cubic and hexagonal cases, our method gives the following result.

\begin{proposition}\label{spfh}
For the spring model we have $Z_{fcc}\in[2.8925234,2.8925241]$, and
$$3.446\cdot10^{-4}\leq Z_{hcp}-Z_{fcc}\leq3.457\cdot10^{-4}$$
so the relative gain of the cubic packing is about $1.2\cdot10^{-4}$.
\end{proposition}

\begin{proof}
This follows from Theorem \ref{poly}, with 120 moments, by using {\tt springs.py}. The matrices are now sums of 12 terms instead of 6000, and the proof of Proposition \ref{err} shows that the errors of the numbers $\tau_k$ are below $10^{-9}$.
\end{proof}

This is quite interesting, because the relative gains for the Lennard-Jones potential, and for neon, argon and krypton, are between $1.3\cdot10^{-4}$ and $2.1\cdot10^{-4}$ at equilibrium. So, most of the effect is already there in the spring model, and comes from the geometry of the 2 packings, rather than from the details of the potential.

Regarding now the other packings, the idea will be that of inserting the hexagonal layers one by one. We take the Fourier transform in the directions of the layers, so that for a wave vector $q\in\mathbb R^2$ the operator $D$ acts on the sequences $(u_i)$ of vectors in $\mathbb C^3$, indexed by the layers. For a word $s=(s_1,\ldots,s_L)$ we denote by $D_s$ the operator $D$ cut to a stack of $L+1$ layers, with steps $s_i$, and we set, with the average being over $q$:
$$E(s)=\frac12\,\mathbb E_q\,Tr\sqrt{D_s}$$

When repeating the period of a packing $w$, the numbers $E(s)/L$ converge to $Z_w$. We have the following result.

\begin{proposition}\label{insert}
We have $E(s)-E(s_1s_1\ldots s_1)=\sum_i\delta_i$, with the sum being over the hexagonal layers of the stack, and with $\delta_i$ being the change of the energy $E$ when the layer $i$ passes from cubic to hexagonal, with the layers below it being those of $s$, and with the layers above it being cubic.
\end{proposition}

\begin{proof}
Consider the words $s^{(i)}=(s_1,\ldots,s_{i-1},s_i,s_i,s_i,\ldots)$ having the same length $L$. We have $s^{(1)}=(s_1,\ldots,s_1)$ and $s^{(L)}=s$, and $s^{(i+1)}$ is either equal to $s^{(i)}$, when $s_{i+1}=s_i$, or is obtained from it by changing the signs of all the steps starting with the step $i+1$, as in the statement.
\end{proof}

Thus, what we have to do is to estimate the numbers $\delta_i$, uniformly over all the possible words below the layer $i$. For this purpose, we fix a number $n$, and we consider the following stacks, with $n$ given steps below the layer $i$. Here we say that the lowest layer is clamped when the operator is cut as above, which means that this layer is still connected by springs to the next one, whose atoms do not move, and that it is free, when these springs are removed.

(1) Let $D_1$ be the operator for the stack formed by the $n$ layers, with the lowest one free, then the layer $i$, hexagonal, and then $m$ cubic layers.

(2) Let $D_2$ be the operator for the same stack, but with the lowest layer clamped, and with the layer $i$ cubic.

(3) Let $D_3,D_4$ be the operators for the $n$ layers alone, clamped from above, and with the lowest layer being free, respectively clamped.

\begin{figure}[h]
\begin{tikzpicture}[scale=.5]
\foreach \x/\t in {0/1,6/2,12/3,18/4}{
\foreach \l in {0,1,2}{\draw[blue,very thick] (\x,\l)--(\x+3,\l);}
\node at (\x+1.5,-1.5) {\small$D_\t$};}
\foreach \x in {0,6}{\foreach \l in {4,5,6}{\draw[brown,very thick] (\x,\l)--(\x+3,\l);}}
\draw[magenta,very thick] (0,3)--(3,3);\draw[brown,very thick] (6,3)--(9,3);
\foreach \x in {6,18}{\foreach \i in {0,1,...,6}{\draw (\x+.5*\i,0)--(\x+.5*\i-.25,-.5);}\draw (\x-.25,-.5)--(\x+3,-.5);}
\foreach \x in {0,6}{\foreach \i in {0,1,...,6}{\draw (\x+.5*\i,6)--(\x+.5*\i+.25,6.5);}\draw (\x,6.5)--(\x+3.25,6.5);}
\foreach \x in {12,18}{\foreach \i in {0,1,...,6}{\draw (\x+.5*\i,2)--(\x+.5*\i+.25,2.5);}\draw (\x,2.5)--(\x+3.25,2.5);}
\node at (-1.2,3){\small$i$};
\end{tikzpicture}
\caption{The stacks $D_1,D_2,D_3,D_4$, for $n=3$, $m=3$. In blue the given layers, in brown the cubic ones, in magenta the hexagonal layer. The hatched ends are the clamped ones.}
\end{figure}

With these conventions, we have the following estimate.

\begin{proposition}\label{bracket}
When there are at least $n$ layers below the layer $i$, and $m$ above it, we have
$$\delta_i\geq\frac12\,\mathbb E_q\left(Tr\sqrt{D_1}-Tr\sqrt{D_2}-Tr\sqrt{D_3}+Tr\sqrt{D_4}\right)$$
with $D_1,\ldots,D_4$ corresponding to the $n$ steps below the layer $i$. We have as well an upper bound of the same type, obtained by exchanging free and clamped.
\end{proposition}

\begin{proof}
We use the formula $\pi\sqrt x=\int_0^\infty\log(1+x/\omega^2)d\omega$, which shows that, for combinations of traces where the dimensions cancel, we can replace $Tr\sqrt D$ by $\frac1\pi\int_0^\infty\log\det(D+\omega^2)d\omega$. So, let us fix $q$ and $\omega$. By eliminating the layers above and below the layer $i$, we obtain a formula as follows, with $D_b,D_a$ being the operators for the layers below and above, and with $Y,R$ being matrices of size $3$, with $Y$ depending only on the layers below and $R$ only on the layers above:
$$\log\det(D+\omega^2)=\log\det(D_b+\omega^2)+\log\det(D_a+\omega^2)+\log\det(Y-R)$$

When the layer $i$ passes from cubic to hexagonal, $D_b$ and $Y$ do not change, and $D_a$ gets replaced by its image under the rotation by $\pi$ around a vertical axis, combined with complex conjugation, which has the same spectrum. Thus, with $R_c,R_h$ being the matrices $R$ in the 2 cases, the change is:
$$\log\det(Y-R_h)-\log\det(Y-R_c)$$

Now when removing the springs which are below the $n$ given layers, the operator decreases, and the matrix $Y$ decreases too. Also, when clamping the atoms below these layers, $Y$ increases. Thus $Y_{free}\leq Y\leq Y_{clamped}$, and since $\log\det$ is increasing, the above change is at least:
$$\log\det(Y_{free}-R_h)-\log\det(Y_{clamped}-R_c)$$

By using now the above formula for the stacks in the statement, backwards, this latter quantity is the combination of the numbers $\log\det(D_j+\omega^2)$, with signs $+,-,-,+$, and by integrating over $\omega$ we obtain the result. The proof of the upper bound is similar.
\end{proof}

We can now formulate our main result regarding the arbitrary packings.

\begin{theorem}\label{all}
For the spring model, and for any periodic packing $w$, with proportion $h$ of hexagonal layers, we have
$$2.1\cdot10^{-4}\,h\leq Z_w-Z_{fcc}\leq5.3\cdot10^{-4}\,h$$
and so the cubic packing has the smallest zero-point energy, among all the packings.
\end{theorem}

\begin{proof}
By Proposition \ref{insert}, and by passing to the limit, it is enough to show that the quantities in Proposition \ref{bracket} are between $2.1\cdot10^{-4}$ and $5.3\cdot10^{-4}$, for some $n$, for all the $2^n$ words, and for $m$ big. Indeed, the layers which are close to the ends have a bounded contribution, which disappears when dividing by $L$.

(1) Given a polynomial $Q$, we first estimate the error made when replacing in Proposition \ref{bracket} the function $\sqrt x$ by $Q$. For a fixed $q$, let $N_j(x)$ be the number of eigenvalues of $D_j$ which are $\leq x$, and $N_a(x)$ be the number of those of $D_a$. When removing the layer $i$, the operator $D_1$ becomes $D_3\oplus D_a$, so by the interlacing of eigenvalues we have $0\leq N_1-N_3-N_a\leq3$. Similarly $0\leq N_2-N_4-N_a\leq3$, and so $|N_1-N_2-N_3+N_4|\leq3$. Thus, by integrating by parts, the error, including the factor $\frac12$, is at most
$$\frac32\int_0^8\left|\frac1{2\sqrt x}-Q'(x)\right|m(x)\,dx$$
with $m(x)$ being the proportion of wave vectors $q$ for which $x$ is between the smallest and the biggest eigenvalue that our stacks can have.

(2) In order to estimate $m(x)$, let $H(q)$ be the matrix of size $6$ for 2 free layers, with the springs inside the layers having half of their strength. Any stack is made of such pairs of consecutive layers, and since each layer belongs to at most 2 pairs, and to at least 1 pair, the eigenvalues are between $\lambda_{min}(H(q))$ and $2\lambda_{max}(H(q))$. Moreover $H=G^*G$, with $||G(q)-G(q')||\leq1.2||q-q'||$, and so the square roots of the eigenvalues of $H$ are Lipschitz functions. By using this, with a grid of $3000^2$ points, we obtain an upper bound for $m(x)$, for any $x$.

(3) We choose $Q$ such that $Q'$ is the polynomial of degree $K-1$ which coincides with $1/2\sqrt x$ at the zeros of a Jacobi polynomial of degree $K$. As in section 4, the sign of the difference only changes at these zeros, and so the integral in (1) can be computed by using the values of $\sqrt x-Q(x)$. With $K=200$ we obtain that the error is smaller than $6.7\cdot10^{-5}$.

It remains to compute the averages of the traces of $Q(D_j)$. These are combinations of the averages of the traces of $T_k(D_j/4-1)$, for $k\leq K$, which only see the layers at distance at most $K/2$ from the layer $i$, and which are trigonometric polynomials of degree at most $K$ in each of the 2 coordinates of $q$, so that the averages can be computed on a grid of $201^2$ points. Now for $|z|<1$ we have the following formula:
$$\log\det\left(1-2zX+z^2\right)=-2\sum_{k\geq1}\frac{z^k}k\,Tr\,T_k(X)$$

With $X=D_j/4-1$ the quantity on the left is, up to a scalar, $\log\det(D_j+s)$ with $s=-2(1+z)^2/z$, and for the combination in Proposition \ref{bracket} this is given by matrices $Y,R$ of size $3$, as in the proof there, which are computed by recurrence on the layers. Thus, by taking $800$ values of $z$ on a circle, we obtain all the needed averages, for all the words of length $n$ at the same time.

Finally, with $n=12$, so for $4096$ words, the lower bounds in Proposition \ref{bracket}, with $Q$ instead of $\sqrt x$, are all bigger than $2.79\cdot10^{-4}$, and the upper bounds are all smaller than $4.61\cdot10^{-4}$. By taking into account the error in (3), we obtain the result. The programs are {\tt wall.cpp} and {\tt wallbound.py}. The computations are in double precision, and we have checked by direct diagonalization, with {\tt wallcheck.py}, that the traces of the matrices $T_k(X)$ are correct up to $10^{-10}$, while an error of $10^{-5}$ would be harmless.
\end{proof}

As an illustration, the hexagonal packing has $h=1$, and a gain of $3.45\cdot10^{-4}$. Numerically, the numbers $\delta_i$ are all between $3.38\cdot10^{-4}$ and $4.00\cdot10^{-4}$, and only depend in a significant way on the nearest 3 or 4 layers.

The same method can be used for the other functions appearing in thermodynamics. As we will see in section 8, the free energy at temperature $T$ is a combination with positive coefficients, up to a constant, of the functions $\log(x+a)$, with $a=(2\pi jT)^2$ and $j\in\mathbb Z$. We have computed numerically, with the program {\tt alltemps.py}, the change of $Tr\log(D+a)$ when a layer passes from cubic to hexagonal, for all the words of 8 steps, continued by cubic layers, with the results in Table \ref{logs}.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$a$&$0$&$0.01$&$0.1$&$1$&$10$&$100$\\
\hline
smallest&$2.77\cdot10^{-3}$&$2.74\cdot10^{-3}$&$2.34\cdot10^{-3}$&$6.97\cdot10^{-4}$&$6.43\cdot10^{-6}$&$1.816\cdot10^{-9}$\\
\hline
biggest&$3.77\cdot10^{-3}$&$3.60\cdot10^{-3}$&$2.82\cdot10^{-3}$&$7.50\cdot10^{-4}$&$6.49\cdot10^{-6}$&$1.817\cdot10^{-9}$\\
\hline
\end{tabular}
\medskip
\caption{\label{logs}The change of $Tr\log(D+a)$ when a cubic layer becomes hexagonal, over the packings below it.}
\end{table}

For $a\to\infty$ both values are equivalent to $\frac5{24}a^{-4}$, by Theorem \ref{four}. The fact that all the values are positive means that for the spring model the cubic packing has the smallest free energy, among all the packings, at any temperature. We do not have a proof of this, the problem being at $a=0$, where $\log x$ is not bounded, and where the approximation by polynomials is less good.

The case $a=0$, which corresponds to high temperatures, is interesting in itself, because for the spring model the classical entropy is the one of the crystals of sticky hard spheres, studied by Elser \cite{els}. For the hexagonal packing we obtain in this way that the entropy per atom is smaller than in the cubic case by $0.001475$, which is the same number as the one found in \cite{els}. For true hard spheres the difference is $0.00115$, and Mau and Huse \cite{mhu} found by simulations that the cubic packing has the biggest entropy, among all the packings. So, Theorem \ref{all} can be thought of as being a quantum analogue of this, at zero temperature.

Let us go back now to the realistic potentials. The static energies of the packings are very simple, as follows.

\begin{proposition}\label{stacked}
For a pair potential $\phi$, the static energy per atom of a packing $w$ is, up to a constant which does not depend on $w$,
$$E_w=\sum_{k\geq2}P_k(w)V_k$$
with $P_k(w)$ being the proportion of pairs of layers at distance $k$ having the same type, $A$, $B$ or $C$, and $V_k$ being the energy of an atom interacting with a layer $A$ at height $kh_0$, minus the same energy for a layer $B$, with $h_0=\sqrt{2/3}$. For the Lennard-Jones potential at $a=a_0$ we have
$$0\leq E_w-\left((1-h)E_{fcc}+hE_{hcp}\right)\leq1.1\cdot10^{-6}\,h$$
and so, among all the packings, the hexagonal one has the smallest static energy.
\end{proposition}

\begin{proof}
The first assertion is clear, because each pair of layers at distance $k$ is counted twice, with a factor $\frac12$. Now observe that $P_2=h$, while $P_3$ is the proportion of triples of equal consecutive steps, so that $1-h-\min(h,1-h)\leq P_3\leq1-h$. The numbers $V_k$ are given by the formula in Proposition \ref{poisson}, and decay exponentially, with the values for the Lennard-Jones potential being
$$V_2=-8.7058\cdot10^{-4}\quad,\quad V_3=-1.0143\cdot10^{-6}\quad,\quad V_4=-1.34\cdot10^{-9}$$
and with $|V_k|$ decreasing by a factor of about 600 at each step. Let $\rho=(1-h)-P_3$, which is the proportion of indices $i$ such that $\sigma_i=\sigma_{i+1}\neq\sigma_{i+2}$, so that $0\leq\rho\leq h$. The quantity in the statement is $-V_3\rho$, plus the contributions of the numbers $V_k$ with $k\geq4$. For these latter contributions, only the sequences of $k$ steps which are neither constant nor alternating matter, and since the number of these sequences, per layer, is at most $2k\rho$, we obtain at most $2\cdot10^{-8}\rho$. Thus the sum is between $0$ and $1.1\cdot10^{-6}h$, as claimed, and the last assertion follows from this, by using $E_{hcp}<E_{fcc}$.
\end{proof}

The same happens for the potentials of neon, argon and krypton, with $|V_3/V_2|<0.001$. That the static energies are almost affine in $h$ was observed by Robles-Navarro, Cooper, Travesset and Schwerdtfeger in \cite{rct}, where the vibrational entropies are discussed too.

Regarding now the zero-point energies, for neon we have computed numerically, with the program {\tt ising.py}, the energies of the 13 packings having a period of at most 6 steps, with the results in Figure \ref{chord}. These energies are very well described by an Ising type formula, as follows:
$$E=J_0+J_1\langle\sigma_i\sigma_{i+1}\rangle+J_2\langle\sigma_i\sigma_{i+2}\rangle+J_3\langle\sigma_i\sigma_{i+3}\rangle+J_4\langle\sigma_i\sigma_{i+4}\rangle+J'\langle\sigma_i\sigma_{i+1}\sigma_{i+2}\sigma_{i+3}\rangle$$

The fit of the 13 energies gives, in microhartree per atom, $J_0=211.7081$, and then:
$$J_1=-0.015071\quad,\quad J_2=-0.001415\quad,\quad J_3=-0.000174$$
$$J_4=-0.000033\quad,\quad J'=-0.000037$$

The energies are reproduced by this formula up to $8\cdot10^{-6}$, while their numerical error, coming from the mesh and from the cutoff, which is here at distance 7, is of the order of $10^{-4}$. Thus the cubic packing is the ferromagnet, the hexagonal packing is the antiferromagnet, and the first couplings decrease by a factor of about 10 at each step. We can see as well in Figure \ref{chord} that the energies of the 11 other packings are all above the chord between the 2 basic packings, by at least $0.001$ microhartree, which is in tune with Theorem \ref{convex}.

\begin{figure}[h]
\begin{tikzpicture}[xscale=9,yscale=130]
\draw[->] (0,0)--(1.07,0) node[right]{\small$h$};\draw[->] (0,0)--(0,.0345);
\foreach \y in {1,2,3}{\draw (-.008,.01*\y)--(.008,.01*\y);\node[left] at (-.008,.01*\y){\small$0.0\y$};}
\foreach \x/\t in {.3333/{1/3},.5/{1/2},.6667/{2/3},1/1}{\draw (\x,-.0006)--(\x,.0006);\node[below] at (\x,-.0006){\small$\t$};}
\draw[brown,dashed] (0,0)--(1,0.03049);
\foreach \x/\y in {0.000/0.00000,0.333/0.01118,0.333/0.01224,0.333/0.01238,0.400/0.01341,0.400/0.01465,0.500/0.01674,0.500/0.01808,0.667/0.02135,0.667/0.02208,0.667/0.02217,0.800/0.02546,1.000/0.03049}{\fill[magenta] (\x,\y) ellipse(.0078 and .00054);}
\end{tikzpicture}
\caption{\label{chord}Zero-point energies of 13 packings of neon atoms, minus the one of the cubic packing, in microhartree per atom, as a function of the proportion $h$ of hexagonal layers.}
\end{figure}

The static energies are above their chord too, but with much smaller deviations.

\section{Temperature and crossovers}

We have seen that, with pair potentials and harmonic vibrations, neon, argon and krypton prefer at zero temperature the hexagonal packing. On the other hand, these gases freeze at a positive temperature $T_m$, and the structure is decided there. At temperature $T$ we must replace the energy by the free energy, which in the harmonic approximation is the static energy, plus the sum over the frequencies $\omega=\sqrt x$ of the following function, in units where $\hbar=k_B=1$:
$$f_T(x)=T\log\left(2\sinh\frac{\sqrt x}{2T}\right)$$

At $T=0$ we recover $\sqrt x/2$. The point now is that our method from section 4 works for these functions too, as in the work of Wheeler and Gordon \cite{wgo}. There is however a problem, coming from the fact that $f_T(x)\to-\infty$ for $x\to0$.

\begin{proposition}\label{fpoly}
Let $0<\varepsilon<t_1<\ldots<t_n$ and $T>0$.
\begin{enumerate}
\item If $P$ is the polynomial of degree at most $2n-1$ which coincides with $f_T$ at the points $t_i$, together with the derivatives, then $f_T\leq P$ on $(0,\infty)$.

\item If $p$ is the polynomial of degree at most $2n$ which coincides with $f_T$ at the points $t_i$, together with the derivatives, and at $\varepsilon$, then $p\leq f_T$ on $[\varepsilon,\infty)$, and $p\leq f_T(\varepsilon)$ on $(-\infty,\varepsilon]$.
\end{enumerate}
\end{proposition}

\begin{proof}
By using the formula of the hyperbolic cotangent as a sum of simple fractions, we have:
$$f_T'(x)=\frac1{4\sqrt x}\coth\frac{\sqrt x}{2T}=\frac T2\sum_{j\in\mathbb Z}\frac1{x+(2\pi jT)^2}$$

By integrating, we obtain that $f_T$ is, up to a constant, a combination with positive coefficients of the functions $\log(x+a)$, with $a\geq0$. Now for any $b>0$ we have:
$$\log\frac{x+a}{b+a}=\int_a^\infty\left(\frac1{b+s}-\frac1{x+s}\right)ds$$

Thus $f_T$ is, up to constants, a combination with positive coefficients of functions of type $-1/(x+s)$, with $s\geq0$. Now if $w$ is the product of the factors $x-z$ over the interpolation points, counted with multiplicities, then the interpolation $H_s$ of $1/(x+s)$ satisfies, as in the proof of Theorem \ref{poly}:
$$\frac1{x+s}-H_s(x)=\frac{w(x)}{w(-s)(x+s)}$$

For (1), $w$ is a square, so this quantity is positive, and we obtain $f_T\leq P$. For (2), $w$ is a square multiplied by $x-\varepsilon$, so for $x\geq\varepsilon$ this quantity is $\leq0$, and we obtain $p\leq f_T$. Finally, we can write $p(x)=f_T(\varepsilon)+(x-\varepsilon)q(x)$, where $q$ is the interpolation at the points $t_i$, with derivatives, of the function $(f_T(x)-f_T(\varepsilon))/(x-\varepsilon)$. This latter function is a combination with positive coefficients of functions of type $1/(x+s)$, because for $-1/(x+s)$ the quotient is $1/((\varepsilon+s)(x+s))$, so as in the proof of Theorem \ref{poly} we have $q(x)\geq0$ for $x\leq\varepsilon$, and this gives the last assertion.
\end{proof}

In order to deal now with the low frequencies, we need to know how many of them we have. We denote by $N(x)$ the proportion of the spectrum contained in $[0,x]$.

\begin{theorem}\label{fbounds}
In the context of Theorem \ref{tail}, for $T>0$ we have
$$\int p(x-e)\,d\mu_R(x)-\int_0^\varepsilon\left(\frac T{2x}+\frac1{4\sqrt x}\right)N(x)dx\leq\int f_T\,d\mu\leq\int P(x+e')\,d\mu_R(x)$$
where $p,P$ are the polynomials from Proposition \ref{fpoly}.
\end{theorem}

\begin{proof}
We use the notations from the proof of Theorem \ref{tail}, with eigenvalues $\rho-e\leq\lambda\leq\rho+e'$. Since $f_T$ is increasing, we have $f_T(\lambda)\leq f_T(\rho+e')\leq P(\rho+e')$, which gives the upper bound. In the other sense, if $\rho-e\geq\varepsilon$ then $f_T(\lambda)\geq f_T(\rho-e)\geq p(\rho-e)$, and if $\rho-e\leq\varepsilon$ then $p(\rho-e)\leq f_T(\varepsilon)$. Thus in both cases we have:
$$p(\rho-e)\leq f_T(\lambda)+\max(0,f_T(\varepsilon)-f_T(\lambda))$$

By averaging, the last term gives $\int_0^\varepsilon f_T'(x)N(x)dx$, and since $\coth y\leq1+1/y$, we have $f_T'(x)\leq T/2x+1/4\sqrt x$. This gives the result.
\end{proof}

The function $N$ can be estimated by using the stability. Indeed, as in the proof of Proposition \ref{stab}, we can find $\kappa_0,m,v>0$ such that $D(q)\geq m||q||^2$ for $||q||\leq\kappa_0$, and $D(q)\geq v$ otherwise. Thus, for $x<v$ and $x\leq m\kappa_0^2$, the eigenvalues in $[0,x]$ come from the ball $||q||\leq\sqrt{x/m}$, and we obtain the following estimate, with $V$ being the volume of the Brillouin zone:
$$N(x)\leq\frac{4\pi}{3V}\left(\frac xm\right)^{3/2}$$

With these ingredients in hand, we can now discuss the crossovers. The same moments can be used for all the temperatures, so the computations are fast. We first show that there cannot be many crossovers. We denote by $S>0$ the static energy of the cubic crystal minus the one of the hexagonal crystal, and by $\Delta(T)$ the same difference for the free energies, with the static energy included.

\begin{proposition}\label{one}
Let $T_0>0$ be such that for any $T\geq T_0$, the internal energies of the vibrations of the $2$ crystals differ by less than $S$. Then $\Delta(T)/T$ is strictly decreasing on $[T_0,\infty)$, and so there is at most one crossover there. For neon, argon and krypton, with the pair potentials from section 6, at the measured lattice constants, this holds with $T_0=9$ K.
\end{proposition}

\begin{proof}
By thermodynamics, for a free energy $F$ with internal energy $E$ we have $(F/T)'=-E/T^2$. Thus $(\Delta/T)'=-(S+\Delta E)/T^2$, with $\Delta E$ being the difference for the vibrations, and this gives the first assertion. Regarding now the second assertion, let us use units where the frequencies are the numbers $\sqrt x$, with $T$ being the temperature in these units. The internal energy for a frequency $\sqrt x$ is:
$$\frac{\sqrt x}2\coth\frac{\sqrt x}{2T}=T+2T\sum_{j\geq1}\frac x{x+j^2A}\quad,\quad A=(2\pi T)^2$$

Here the first term, which is the energy of a classical oscillator, disappears when making the difference. As for the other terms, we develop $x/(x+a)$ at the point $x=5$, which is close to the middle of the spectrum:
$$\frac x{x+a}=\frac5{5+a}+\sum_{k=1}^{n-1}\frac{(-1)^{k-1}a(x-5)^k}{(5+a)^{k+1}}-\frac{a(x-5)^n}{(x+a)(5+a)^n}$$

We take $n$ even, and we denote by $\mu_k,\mu_k'$ the means of $(x-5)^k$ for the 2 crystals, with the interaction being cut at $R=10$, and by $e_0$ the sum over the 2 crystals of the numbers $\max(e,e')$ from Theorem \ref{tail}. By using $\sum_jj^{-2}=\pi^2/6$ we obtain, for the 3 frequencies of an atom:
$$|\Delta E|\leq\frac1{4T}\left(1.001e_0+\sum_{k=1}^{n-1}\frac{|\mu_k-\mu_k'|}{(5+A)^{k-1}}+1.001\,\frac{\mu_n+\mu_n'}{(5+A)^{n-1}}\right)$$

Here the factors $1.001$ cover the fact that the spectrum of the truncated matrices can start slightly below $0$. The quantity on the right is decreasing in $T$, so it is enough to compute it at $T_0=9$ K. With the numbers from Proposition \ref{err}, and with $n\leq22$, our program {\tt unique.py} finds, in kelvins, the bounds $0.0175$, $0.0765$, $0.0176$ for neon, argon and krypton, while the values of $S$ are $0.0323$, $0.1265$, $0.1772$.
\end{proof}

By combining this with the bounds from Theorem \ref{fbounds}, we obtain the following result.

\begin{theorem}\label{cross}
For neon, argon and krypton, with the pair potentials from section 6, with all neighbors included, at the measured lattice constants, and in the harmonic approximation, there is exactly one temperature $T_c$ where the $2$ crystals have the same free energy, with
$$T_c\in[14.9,15.7]\quad,\quad T_c\in[52.6,54.7]\quad,\quad T_c\in[73.4,76.6]$$
in kelvins. The hexagonal crystal has the lower free energy for $T<T_c$, and the cubic crystal has the lower free energy for $T>T_c$.
\end{theorem}

\begin{proof}
At a given temperature, we use Theorem \ref{fbounds}, with moments up to order 120. The static energies are computed as in Proposition \ref{poisson}, because at the distances where the 2 packings differ the potential is a combination of powers, plus the exponential term, which is very small there. Since the unit of energy of the vibrations, in kelvins, is only known to be in a small interval $[u,v]$, for the signs at $T_1,T_2$ we work in units where this unit is $1$, at the temperatures $T_1/u$ and $T_2/v$.

(1) At the 2 ends of the above intervals, the program {\tt crossover.py} shows that $\Delta(T_1)>0$ and $\Delta(T_2)<0$. By Proposition \ref{one}, there is exactly one crossover on $[T_0,\infty)$, and it is between $T_1$ and $T_2$.

(2) On $[0,T_0]$ we must show that $\Delta>0$. For this purpose we use the fact that the free energy is a concave function of $T$. Thus, for a mesh of 72 intervals, we have on each interval a lower bound for the cubic crystal, given by the chord, and an upper bound for the hexagonal crystal, given by the lines through the points outside the interval, as in the proof of Theorem \ref{dens}. The same program finds that we have $\Delta\geq0.039$, $0.331$, $0.493$ microhartree on this interval.
\end{proof}

\begin{figure}[h]
\begin{tikzpicture}[xscale=.4,yscale=26]
\draw[->] (0,0)--(26.5,0) node[right]{\small$T$};\draw[->] (0,-.085)--(0,.1);
\foreach \y in {-.05,.05}{\draw (-.15,\y)--(.15,\y);\node[left] at (-.15,\y){\small$\y$};}
\foreach \x in {5,10,15,20,25}{\draw (\x,-.002)--(\x,.002);\node[below] at (\x,-.002){\small\x};}
\foreach \x/\a/\b in {0.00/0.0709/0.0728,2.00/0.0706/0.0727,4.00/0.0680/0.0705,6.00/0.0603/0.0632,8.00/0.0486/0.0519,10.00/0.0351/0.0388,12.00/0.0210/0.0251,13.00/0.0138/0.0182,14.00/0.0066/0.0113,15.00/-0.0005/0.0043,16.00/-0.0077/-0.0026,17.00/-0.0149/-0.0096,18.00/-0.0221/-0.0165,20.00/-0.0364/-0.0303,22.00/-0.0507/-0.0441,24.60/-0.0692/-0.0620}{\draw[magenta,very thick] (\x,\a)--(\x,\b);\draw[blue] (\x-.15,\a)--(\x+.15,\a) (\x-.15,\b)--(\x+.15,\b);}
\node[magenta] at (6,.085){\small hexagonal};\node[blue] at (21.5,.02){\small cubic};
\end{tikzpicture}
\caption{Bounds for the difference between the free energies of the cubic and the hexagonal crystals of neon, in microhartree per atom, at several temperatures, in K.}
\end{figure}

Numerically, by direct integration over the Brillouin zone, the crossovers are at $15.3$, $53.6$ and $75.0$ K. These are well below the melting temperatures, which are $24.6$, $83.8$ and $115.8$ K. Thus, even in the absence of other forces, the cubic crystal wins against the hexagonal one when the 3 gases freeze. What happens upon cooling is another question. Transforming a cubic crystal into a hexagonal one requires moving all the layers, and the gain is less than 0.2 K per atom, so the crystal might very well stay cubic.

It is natural to ask if other packings can appear between the 2 phases. By Proposition \ref{stacked} the static energy is almost affine in $h$, and slightly above the chord, so that everything depends on the vibrations. For the 13 packings considered in section 7, we have computed numerically the free energies, with the program {\tt polytypes.py}, and the results for neon are in Figure \ref{poly13}. At the crossover the free energies of the 11 other packings are bigger than the common value for the 2 basic ones, by 0.004 to 0.012 microhartree for neon, 0.017 to 0.047 for argon, and 0.024 to 0.066 for krypton, and the same holds at the other temperatures, with respect to the chord. So, in this model the passage from hexagonal to cubic is direct, with no intermediate packing being stable, and with an energy barrier for mixing the 2 packings. In xenon, where the transition is produced by pressure, no intermediate phase was observed either \cite{cyn}.

\begin{figure}[h]
\begin{tikzpicture}[xscale=9,yscale=26]
\draw[->] (0,0)--(1.17,0) node[right]{\small$h$};\draw[->] (0,-.085)--(0,.085);
\foreach \y in {-.05,.05}{\draw (-.008,\y)--(.008,\y);\node[left] at (-.008,\y){\small$\y$};}
\foreach \t/\y in {0/-0.07179,15.3/0.00000,24.6/0.06581}{\draw[brown,dashed] (0,0)--(1,\y);\node[right] at (1.01,\y+.009){\small$\t$ K};}
\foreach \x/\y in {0.000/0.00000,1.000/-0.07179,0.667/-0.04608,0.500/-0.03438,0.500/-0.03301,0.400/-0.02748,0.400/-0.02620,0.800/-0.05633,0.333/-0.02290,0.333/-0.02181,0.667/-0.04682,0.333/-0.02167,0.667/-0.04598}{\fill[blue] (\x,\y) ellipse(.0065 and .00225);}
\foreach \x/\y in {0.000/0.00000,1.000/0.00000,0.667/0.00717,0.500/0.00638,0.500/0.01223,0.400/0.00535,0.400/0.01117,0.800/0.00466,0.333/0.00450,0.333/0.00944,0.667/0.00448,0.333/0.01025,0.667/0.00788}{\fill[magenta] (\x,\y) ellipse(.0065 and .00225);}
\foreach \x/\y in {0.000/0.00000,1.000/0.06581,0.667/0.05542,0.500/0.04319,0.500/0.05260,0.400/0.03494,0.400/0.04432,0.800/0.06015,0.333/0.02919,0.333/0.03715,0.667/0.05108,0.333/0.03845,0.667/0.05656}{\fill[brown] (\x,\y) ellipse(.0065 and .00225);}
\end{tikzpicture}
\caption{\label{poly13}Free energies of 13 packings of neon atoms, minus the one of the cubic packing, in microhartree per atom, as functions of the proportion $h$ of hexagonal layers, at $3$ temperatures. In the middle we have the crossover temperature.}
\end{figure}

There are several other effects which are not included here. The forces between 3 atoms are known to modify the static difference, by $-0.05$, $-0.03$ and $+0.01$ microhartree for neon, argon and krypton, according to \cite{rpf}, with a good part of this coming from cancellations. When adding these values to our static differences, the crossovers computed numerically move to about 8 K, 50 K and 76 K. Also, the vibrations of neon are not harmonic, and the lattice constant changes with the temperature. When changing the lattice constant of neon from $4.46$ to $4.55$ \AA, which is the range for the solid, the crossover only moves from $15.3$ to $15.1$ K. Finally, at the melting temperature we should compare as well with the liquid, and at a given pressure the volumes of the 2 crystals are slightly different. These questions are not discussed here.

As a conclusion, for neon at $L=4.464$ \AA\ the static energy prefers the hexagonal packing by $0.102$ microhartree, the zero-point vibrations give back $0.03$ to the cubic one, and the thermal vibrations give back the rest at about $15.3$ K. The cubic structure of the crystals growing from the liquid, at $24.6$ K, is in agreement with this, while the fact that the structure remains cubic when cooling down is not explained by our computations, and must come from the above-mentioned effects, or from the difficulty of moving the layers.

There are many interesting questions left, as follows.

\begin{question}
Is the free energy of the cubic packing the smallest one, among all the packings, at any temperature, for the spring model? Is the zero-point energy of the cubic packing the smallest one, for more general potentials? Is the inequality in Theorem \ref{convex} true for any $k$, and is there an analogue of it for the zero-point energy? Do the anharmonic vibrations preserve the signs found here?
\end{question}

In the first question the difficulty is at high temperatures, see Table \ref{logs}, where the statement is that the cubic packing has the biggest classical entropy, among all the packings. Regarding the last question, the simulations in \cite{wua} suggest that the answer might be negative for the Lennard-Jones potential, when $\Lambda$ is big enough.

\end{document}